\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm}
\hypersetup{
  pdftitle={Inner Product Requires 2\string^\string{Omega(n\string^(1/4))\string} Gates in Depth-Two Threshold Circuits},
  pdfauthor={Zachary A. Hampton and Bilal Khan},
  pdfsubject={Average-case circuit lower bounds and probabilistic sign rank}
}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\leansource}[2]{\href{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000146-inner-product-depth-two-threshold/lean/ThresholdCircuits/#1}{\texttt{#2}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\THR}{\mathrm{THR}}
\newcommand{\AND}{\mathrm{AND}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\ip}{H_n}
\newcommand{\X}{\mathcal X}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sep}{sep}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Bin}{Bin}
\begin{document}
\preprinttitle{Inner Product Requires \(2^{\Omega(n^{1/4})}\) Gates\\
in Depth-Two Threshold Circuits}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
For every fixed \(0<\alpha\le 1/2\), a depth-two real threshold circuit
that agrees with \(\ip(x,y)=(-1)^{x\cdot y}\) on at least a
\(1/2+\alpha\) fraction of uniform pairs of \(n\)-bit strings needs
\(2^{\Omega_\alpha(n^{1/4})}\) gates. The same bound holds for a
real threshold of arbitrary private comparisons \([a(x)\ge b(y)]\).
With \(D\) fixed intervening layers of unbounded fan-in AND and OR
gates and free negations, we obtain a lower bound of
\(2^{\Omega_{\alpha,D}(n^{1/(8D+4)})}\) on gates plus wires.

This improves the depth-two exponent \(1/12\) in Anthropic's note
000146. Our input is its Lean-verified block certificate
(Theorem~\ref{thm:bc} below). A degree-\(3N\) polynomial with controlled
norm and denominators takes a nonzero integer value at \(\ip I_t\).
It vanishes to order at least \(N/2\) on sums of at most
\(2^{\sqrt n/3}\) terms \(A(x)b(y)\) with matrix \(A\) and scalar \(b\),
allowing errors of rank at most \(r\) per block and arbitrary errors
on a fraction \(\delta\) of blocks if \(\delta+r/t\le 2^{-256}/3\).

We bound the degree of each polynomial entry by its distance below
the diagonal and share column functions across all nodes at each
level of a magnitude search. The degree bound survives successive
divisions. A companion Lean~4.36.0 development (40 modules, 542 named
theorems, no \texttt{sorry}, standard axioms only) formally proves
Theorems~\ref{thm:matrix}, \ref{thm:main}, and~\ref{thm:boolean} taking
Theorem~\ref{thm:bc} as an explicit proof argument; an accompanying
Python script checks finite instances with exact arithmetic.
\par\smallskip\noindent
\makebox[\linewidth][c]{\footnotesize\urlstyle{sf}\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/THR2_InnerProduct_LowerBounds}}
\end{abstract}

\section{The circuit bounds}\label{sec:results}

A private comparison lets two parties compute arbitrary real numbers
from their own inputs and reveals one bit, which says whose number is
larger, with ties awarded to the first party. How many such bits does
a single weighted vote need to predict whether the number of
coordinates where both strings have a one is odd?

Write \(X=\F^n\), \(Q=2^n\), and \(\ip(x,y)=(-1)^{\sum_i x_i y_i}\).
We draw \(x,y\) independently and uniformly from \(X\). A threshold
gate tests a real affine form for nonnegativity. We encode its two
outputs as signs, with either choice of orientation. Internal gates
output bits. The inputs to the final gate may include direct wires
from the original bits. We write \(\log=\log_2\) and reserve \(\ln\)
for the natural logarithm.

\begin{theorem}[Private comparisons]\label{thm:main}
Fix \(0<\alpha\le 1/2\). Suppose a real threshold of \(q\) comparisons
\([a_i(x)\ge b_i(y)]\), with arbitrary \(a_i,b_i:X\to\R\), has
agreement at least \(1/2+\alpha\) with \(\ip\). There are constants
\(c_\alpha>0\) and \(n_\alpha\) such that for \(n\ge n_\alpha\),
\[
                     q+1\ \ge\ 2^{c_\alpha n^{1/4}} .
\]
This includes \(\THR^2=\THR\circ\THR\) with unrestricted real weights.
The count includes the output gate and allows free direct input wires.
\end{theorem}

Indeed, a bottom gate with test \(u\cdot x+v\cdot y\ge\theta\)
compares \(u\cdot x\) with \(\theta-v\cdot y\). Setting \(\alpha=1/2\)
gives the result for exact computation. The functions in a private
comparison may depend on \(n\) and on the gate. We charge one gate for
the comparison, regardless of the cost of computing the two functions.
In the next result we count wires between gates and direct input
wires as well.

\begin{theorem}[Boolean layers]\label{thm:boolean}
Fix \(0<\alpha\le1/2\) and an integer \(D\ge0\). Between the comparisons
and the real output threshold, allow unbounded fan-in \(\AND,\OR\)
gates with at most \(D\) such gates on each path. Negations on wires are
free. Sharing, skipped layers, constants, and direct input wires are
allowed. If the agreement is at least \(1/2+\alpha\), the number \(s\)
of gates and wires satisfies
\[
                        s\ \ge\ 2^{\Omega_{\alpha,D}(n^{1/(8D+4)})}.
\]
\end{theorem}

Three unrestricted threshold layers suffice for \(\ip\) with \(O(n)\)
gates. Compute
\(x_i y_i\) for all \(i\), compare their sum \(z\) to each
\(j=1,\ldots,n\), and take the sign of
\(1+2\sum_{j=1}^n(-1)^j[z\ge j]=(-1)^z\).

\subsection{Prior work and the role of the certificate}

The sign rank of a sign matrix is the minimum rank of a real matrix
with those signs and no zero entries. The spectral bound of
\citet{Forster} gives sign rank at least \(Q/\norm{\ip}_{\rm op}=\sqrt Q\)
for \(\ip\), since distinct Walsh rows are orthogonal.
\citet{RS} obtained exponential sign rank for a function in
\(\mathrm{AC}^0\) and an exponential lower bound for a threshold of
majorities. With bottom weights in \(\{-W,\ldots,W\}\), each bottom
gate has at most \(2nW+1\) distinct rows, one per possible row sum.
The comparison \([i\ge j]\) has a full-rank triangular value matrix even
though \(i-j+1/2\) represents its signs with rank at most two.
\citet{CM} exhibited a function of sign rank \(2^{\Omega(n^{1/4})}\)
with linear-size unrestricted depth-two threshold formulas. This rules
out a general polynomial bound on sign rank in terms of formula size.

\citet{Werby} proved that an adaptive tree asking at most \(k\) private
comparisons per path has absolute correlation with \(\ip\) at most
\(\Pr[\Bin(\floor{n/2},1/2)\le k]\). This gives exponentially small
correlation for \(k\le(1/4-\delta)n\) at fixed \(\delta>0\), even
with arbitrary postprocessing of \(k\) comparisons. Our results
restrict the postprocessing and allow many more comparisons.

\citet{AW} connected threshold circuits with probabilistic sign rank
and rigidity. Building on this approach, \citet[Theorems 1.1 and 10.1]{Claude}
proved a \(2^{\Omega_\alpha(n^{1/12})}\) lower bound for \(\THR^2\)
at constant advantage in Anthropic's \emph{note 000146}. That work
supplies the block certificate, the search over magnitudes, the
rank-one division trick, and the passage from approximate to exact
vanishing. Section~\ref{sec:certificate} states the imported result.
We prove the subsequent steps, including the versions of those
arguments used here.

\subsection{Where the fourth root comes from}

Suppose a random real matrix has rank at most \(R\), absolute entries
between \(1\) and \(2^B\), and signs that predict \(\ip\) with fixed
advantage at each entry. Put \(L=\ceil{\log(B+2)}\). For this regime,
note 000146 gives \((\log B)^2\log(2R)=\Omega(n^{1/4})\).
We prove
\[
              (n^{1/4}+L)\log(2R(L+2))=\Omega(\sqrt n).
\]
For a vote of \(s\) comparisons we can make \(L\) and \(\log(2R)\)
both \(O_\alpha(\log(2s))\). Thus either the search already has length
of order \(n^{1/4}\), or the logarithmic factor must be that large.

The cost of a reciprocal explains the difference. With a rank-one
correction in a block of size \(t\), a polynomial in \(f\) of degree
less than \(t\) approximates \(1/f\). If \(f\) has degree \(b\), this
can cost nearly \(bt\) degrees in the original variables. We allow a
rank-\(b\) correction and run the same construction on \(b\) interleaved index sets. Each
power of the denominator then advances \(b\) positions below the
diagonal. The distances add in matrix products, so the total degree
along any surviving term is less than \(t\). To turn this local fact
into a global rank bound, all nodes at the same depth use one common
list of column functions. Finally, coarser cuts are less frequent.
Wider exclusion intervals around them allow more accurate comparisons
at a smaller degree cost.

\section{Imported block-certificate interface}\label{sec:certificate}

A block table \(M\) assigns a complex \(t\times t\) matrix \(M(x,y)\)
to every cell of \(X\times X\). We use
\[
 \norm{M}=\max_{x,y}\norm{M(x,y)}_{\rm op},
 \qquad \chi(x,y)=\ip(x,y)I_t,
 \qquad \eps=\frac{1}{3\cdot 2^{256}} .
\]
The operator norm is Euclidean. In particular, a block whose entries
have modulus at most \(A\) has norm at most \(tA\), by the Frobenius
norm bound. Write \(\sep(L)\le S\) if there exist matrix-valued functions
\(A_i:X\to\C^{t\times t}\) and scalar functions \(b_i:X\to\C\) with
\begin{equation}\label{eq:sep}
                 L(x,y)=\sum_{i=1}^S A_i(x)b_i(y).
\end{equation}
The same scalar functions must work in every block position. Ordinary
rank will always refer to an individual block or a scalar matrix.

For a polynomial \(G\) in the \(Q^2t^2\) entries let
\(\ord_M G\ge d\) mean that \(G(M+Y)\), in independent increment
variables \(Y\), has no monomial of total degree less than \(d\).
For real \(d\) this means order at least \(\ceil d\). Equivalently,
\([u^l]G(M+uY)\) is the zero polynomial in \(Y\) for each integer
\(0\le l<d\), since it collects exactly the degree-\(l\) terms.

\begin{theorem}[Imported from note 000146, Lean 4]\label{thm:bc}
Let \(n\ge4000\) be even, \(t=2^\kappa\le n\) with
\(\kappa\ge0\) an integer, and \(s_0\) a positive integer with
\(s_0^2\ge 2n\). Put \(g=1542s_0\). For every sufficiently large
integer \(N\) there exists a homogeneous polynomial \(G\) of degree
\(3N\) over \(\C\) in the block entries with the following properties.
\begin{enumerate}
\item \(2^{gN}G\) has integer coefficients, and
\(G(\chi)\in\Z\setminus\{0\}\).
\item For every \(c>0\), if \(\norm M\le c\) then
\(\lvert G(M)\rvert\le(64c^3)^N\).
\item For all block tables \(M,L_0\), integers \(S,r\ge0\), and
sets \(Z\subseteq X\times X\), the conditions
\begin{align}
 \sep(L_0)&\le S\le 2^{\sqrt n/3}, \label{eq:rootsep}\\
 \rank\bigl(M(x,y)-L_0(x,y)\bigr)&\le r
                  \quad\text{for every }(x,y)\in Z,\label{eq:rootrk}\\
 \frac{|Z^c|}{Q^2}+\frac rt&\le\eps \label{eq:rootfrac}
\end{align}
imply \(\ord_M G\ge\floor{(N+1)/2}=\ceil{N/2}\).
There is no condition on \(M-L_0\) outside \(Z\).
\end{enumerate}
\end{theorem}

\paragraph{Source and translation.}
We use the \texttt{ThresholdCircuits} namespace of \citet{Claude}.
There \leansource{Main.lean}{polynomial\_exists} proves
\leansource{Polynomial/Statement.lean}{PolynomialExists}. Apply it at
\(n,\kappa\) to get an auxiliary polynomial for each sufficiently
large \(N\). The relevant file is
\leansource{LowerBounds/Certificate.lean}{LowerBounds/Certificate.lean}.
Its theorem \texttt{isCertificate\_composite}, with \(s=s_0\), gives
all five fields of \texttt{IsCertificate} above. The later theorem
\texttt{certificate} specializes to scalar blocks.

Identify the \(\kappa\)-bit strings with the block indices
\(0,\ldots,t-1\) in any fixed order. Then
\leansource{LowerBounds/ThreeCopies.lean}{hadamardBlocks} is \(\chi\),
\leansource{LowerBounds/LowRank.lean}{LowRank} means \eqref{eq:sep},
and \leansource{LowerBounds/Parameters.lean}{sparsity} equals \(\eps\).
The field \texttt{integral} represents the scaled evaluation function
by an integer polynomial. Equality on all complex inputs implies
coefficient equality by univariate uniqueness applied one variable
at a time. The predicate \texttt{VanishesToOrder} bounds from below
the total degree of each Taylor monomial, including mixed terms.
Throughout we use
\begin{equation}\label{eq:g}
                  s_0=\ceil{\sqrt{2n}},\qquad
                  g=1542\ceil{\sqrt{2n}}.
\end{equation}

\section{A rank and magnitude tradeoff}\label{sec:matrix}

We first state the intermediate result. Its input can be a distribution
on real matrices with arbitrarily dependent entries. The logarithm of
the magnitude range is at most \(B\), so the number of search levels per
matrix is of order \(\log B\).

\begin{theorem}[Probabilistic sign rank with a magnitude bound]\label{thm:matrix}
Let \(n\ge2\) be even. Suppose \(P\) is a random real \(Q\times Q\)
matrix of rank at most \(R\ge1\) with \(1\le |P(x,y)|\le 2^B\)
almost surely at every cell, where \(R\) is an integer and \(B\ge2\).
For some \(0<\gamma\le1\) and \(0\le p\le1-\gamma\), assume
\begin{equation}\label{eq:gap}
 \Pr[P(x,y)>0]\begin{cases}
 \ge p+\gamma &\text{if }\ip(x,y)=1,\\
 \le p        &\text{if }\ip(x,y)=-1 .
 \end{cases}
\end{equation}
Define
\[
 m=\ceil{2\gamma^{-2}\ln(4/\eps)},\qquad L=\ceil{\log(B+2)}.
\]
There is an absolute constant \(c_0>0\) such that
\begin{equation}\label{eq:trade}
 \bigl(m^2\log(2m)n^{1/4}+m(L+1)\bigr)
              \log\bigl(2mR(L+2)\bigr)\ \ge\ c_0\sqrt n .
\end{equation}
\end{theorem}

A single score matrix of high average agreement
already gives the pointwise gap in this theorem.

\begin{lemma}[Translation]\label{lem:translation}
Suppose the signs of a deterministic real matrix \(T\), with no zeros,
agree with \(\ip\) on a fraction at least \(1/2+\delta\) of the
square, for \(0<\delta\le1/2\). A distribution preserving its rank
and multiset of absolute entries satisfies \eqref{eq:gap} with
\(p=1/2-\delta\) and \(\gamma=2\delta\).
\end{lemma}
\begin{proof}
Draw \(a,b\) independently and uniformly from \(X\), and set
\[
 P(x,y)=(-1)^{x\cdot b+a\cdot y+a\cdot b}\,T(x+a,y+b).
\]
These are row and column permutations followed by row and column
signs. The exponent cancels the three extra terms in
\((x+a)\cdot(y+b)\). Thus at each fixed cell the new sign is correct
exactly when the old sign was correct at a uniform cell. For a negative
target the probability of a positive sign is at most \(1/2-\delta\).
For a positive target it is at least \(1/2+\delta\).
\end{proof}

We prove Theorem~\ref{thm:matrix} in Sections~\ref{sec:grid}--\ref{sec:leaves}.
First fix a vote and a tree that locates the magnitudes of its inputs.
At depth zero the certificate vanishes to high order on a family of
block tables. At each subsequent depth we allow a separate polynomial
table for each node, subject to a common restriction on the column
functions. An approximate merger of two children into one parent
will propagate exact vanishing from parents to children. At the leaves
this forces the certificate to be small at \(\chi\).

\section{A common search for the magnitudes}\label{sec:grid}

\subsection{Fixing the vote}

Draw \(m\) independent whole matrices \(P_1,\ldots,P_m\) from the law
in Theorem~\ref{thm:matrix}. For \(\sigma\in\{-1,1\}^m\) let
\(V(\sigma)\) be \(+1\) if strictly more than \(m(p+\gamma/2)\)
coordinates are positive, and \(-1\) otherwise. For fixed \(x,y\),
let \(Y_i=[P_i(x,y)>0]\). Their common mean is at least \(p+\gamma\)
on a positive cell and at most \(p\) on a negative cell.

For completeness, for any variable \(Y\in[0,1]\) put
\(\phi(\lambda)=\ln\E\exp(\lambda(Y-\E Y))\).
At zero both \(\phi\) and \(\phi'\) vanish. The second derivative is
the variance under the law reweighted by \(\exp(\lambda Y)\), at most
\(1/4\) by taking the second moment about \(1/2\). Hence
\(\phi(\lambda)\le\lambda^2/8\) for both signs of \(\lambda\).
Independence and Markov's inequality with \(\lambda=4u\) give
\(\Pr[\sum_i(Y_i-\E Y_i)\ge mu]\le\exp(-2mu^2)\) for \(u>0\).
Taking \(\lambda=-4u\) gives the lower tail. For either target sign,
the relevant one-sided event at \(u=\gamma/2\) contains every voting
error, including a tie when the target is positive. Its probability is
at most \(\exp(-m\gamma^2/2)\le\eps/4\).

The expectation of the fraction of errors is the average of these
probabilities. Fix draws obeying the rank and magnitude bounds for
which the error fraction is at most \(\eps/4\). This step used
independence only across draws.

\subsection{Nested cuts and good cells}\label{sec:cuts}

Set
\begin{equation}\label{eq:width}
 w=\ceil{n^{1/4}},\qquad W=\frac{32mw}{\eps},\qquad
 w_j=w\,2^{\floor{j/2}}\quad(0\le j\le L).
\end{equation}
For a common offset \(\rho\) uniform in \([0,2^LW)\), use the grids
\(\Gamma_j=\rho+2^jW\Z\). They satisfy
\(\Gamma_{j+1}\subset\Gamma_j\). For a fixed real \(u\), the offset
modulo \(2^jW\) is uniform because the largest period is an integer
multiple of this one. Since \(2w_j\le 2^jW\),
\[
             \Pr[\dist(u,\Gamma_j)<w_j]=\frac{2w_j}{2^j W}.
\]
For one cell, a union bound over the \(m\) numbers
\(u_i=\log|P_i(x,y)|\) and all scales gives failure probability at most
\[
 \frac{2mw}{W}\sum_{j\ge0}2^{\floor{j/2}-j}
      =\frac{2mw}{W}\sum_{q\ge0}(1+1/2)2^{-q}
      =\frac{3\eps}{16}.
\]
Fix an offset by averaging over cells. Let \(Z\) consist of the cells
where the vote is right and all the distances are at least the
prescribed widths. Then
\begin{equation}\label{eq:bad}
                     |Z^c|/Q^2\le\eps/4+3\eps/16
                                  =7\eps/16<\eps/2.
\end{equation}

For each \(u_i\in[0,B]\) in turn, ask one question per scale, from
\(L\) down to zero. At scale \(L\) the spacing \(2^LW>B\) permits at
most one grid point in \([0,B]\). If present, split at this point.
Otherwise record a dummy answer. Each possible answer determines a
full half-open interval between consecutive points of \(\Gamma_L\)
containing \(u_i\), with left endpoint included. At each lower scale
\(j\) bisect the previous full interval at its midpoint in \(\Gamma_j\).
Always test \(u_i<c\), so equality goes to the right. An impossible
branch may be filled with dummy queries. This gives a binary tree of
depth
\[
                             a=m(L+1)
\]
with a prescribed scale \(j(i)\) for the step from depth \(i\) to
\(i+1\), \(0\le i<a\). Each scale occurs \(m\) times. The letter
\(i\) will index depth from now on, and \(q\) will index matrices.

Let \(Z_v\) be the good cells reaching a node \(v\). At each depth
these sets partition \(Z\) after empty sets are discarded. A genuine
query \(|P_q|<\tau\), with \(\tau=2^c\) and \(c\in\Gamma_j\), obeys
\begin{equation}\label{eq:gapcut}
 \frac{|P_q(x,y)|}{\tau}\le 2^{-w_j}\quad\text{or}\quad
 \frac{|P_q(x,y)|}{\tau}\ge 2^{w_j}\qquad ((x,y)\in Z_v).
\end{equation}
At every nonempty leaf \(v\), for each \(q\) there is a number
\(\lambda_{v,q}>0\) such that
\begin{equation}\label{eq:leafrange}
          1\le |P_q(x,y)|/\lambda_{v,q}\le 2^W
                         \qquad ((x,y)\in Z_v).
\end{equation}
Indeed the final interval has length \(W\) on the logarithmic scale.
If its left endpoint is \(c\), set \(\lambda_{v,q}=2^c\).

\section{Division with a degree bound}\label{sec:division}

Index block positions by \(0,\ldots,t-1\). A matrix of polynomials in a
list of variables is \emph{graded} here if it is strictly lower triangular
and its \((l,s)\) entry has total degree at most \(l-s\) for \(l>s\).
The zero polynomial satisfies every upper degree bound. Sums and
differences preserve this condition. So do products, since a nonzero
summand in the \((l,s)\) entry has an intermediate index \(d\) with
\(s<d<l\), and \((l-d)+(d-s)=l-s\).

\begin{lemma}[Graded inverse]\label{lem:inverse}
Let \(1\le b\le t\) be an integer. For each \(\zeta>0\) there are
a polynomial matrix \(\Pi_b(f)\) in a scalar \(f\) and a matrix
\(E_b(f)\) defined for \(f\ne0\), both depending on \(\zeta\), with
\[
 \rank E_b(f)\le b,\qquad
 \norm{\Pi_b(f)+E_b(f)-f^{-1}I_t}_{\rm op}\ \longrightarrow\ 0
                   \quad(\zeta\downarrow0).
\]
Convergence holds uniformly on any finite set of nonzero complex
values. If \(A,f\) are scalar polynomials in common variables with
\(\deg A,\deg f\le b\), then \(A\Pi_b(f)\) is graded. In particular
\(\Pi_b(f)\) can be multiplied on the left by any graded matrix in
these variables while preserving the grading.
\end{lemma}
\begin{proof}
For each residue \(r=0,\ldots,b-1\), on the indices \(r+b i<t\) set
\[
    (E_b(f))_{r+b i,r+b j}=\frac{(f/\zeta)^{i-j}}{f}.
\]
Set entries between different residues to zero. Within a residue
this is the outer product of \(((f/\zeta)^i)_i\) and
\(((f/\zeta)^{-j}/f)_j\). Thus the rank is at most \(b\), even when
the index sets have unequal lengths. Define \(\Pi_b(f)\) by negating
the strict lower part of \(E_b(f)\) and setting all other entries to
zero. For \(l-s=kb\) with \(k\ge1\), its entry is
\begin{equation}\label{eq:stride}
                     -\,f^{k-1}/\zeta^k.
\end{equation}
The diagonal of \(\Pi_b+E_b\) is exactly \(1/f\). The remaining upper
entries at distance \(kb\) are \(\zeta^k/f^{k+1}\), tending uniformly
to zero on a finite set as claimed, also in norm by the entry bound.
After multiplication by \(A\), the degree in \eqref{eq:stride} is at
most \(b+(k-1)b=kb=l-s\). Taking \(A=1\) and using closure under
products proves the final assertion.
\end{proof}

For example, with \(b=2\) the even and odd coordinates each carry
one rank-one correction. The polynomial entries on subdiagonals
\(2,4,6\) are \(-1/\zeta,-f/\zeta^2,-f^2/\zeta^3\).
A quadratic numerator can multiply all three without violating any
of the three degree bounds. The same distance calculation applies
through any number of products.

\section{Allocating rank and accuracy}\label{sec:account}

A query of scale \(j\) will consume residual rank \(b_j\) and cost at
most \(5g/h_j\) in order of vanishing divided by \(N\). Reserve an
additional rank \(b_*\) for the final rational approximation. Set
\begin{align}
 \eta&=\tfrac12(28\cdot64)^{-4},\quad
 K=\min\{k\in 2\Z_{>0}:2\cdot3^{-k}\le\eta/m\},\quad
 b_*=mK(\ceil W+1),\label{eq:leafparams}\\
 h_j&=256mg\,2^{\floor{j/4}},\qquad
 b_j=2\left\lceil\frac{h_j+g+2}{2w_j}\right\rceil ,
                         \qquad 0\le j\le L.\label{eq:scale}
\end{align}
Define the total rank allowance and block size by
\begin{equation}\label{eq:t}
 U=b_*+m\sum_{j=0}^L b_j,\qquad
 t=\text{the least power of two at least } 2U/\eps .
\end{equation}
The even integers \(b_j\) satisfy \(b_j w_j\ge h_j+g+2\).
All strides, including \(b_*\), lie between \(1\) and \(U\le t\).
For \(0\le i\le a\) define
\begin{equation}\label{eq:budgets}
 u_i=b_*+\sum_{d=i}^{a-1}b_{j(d)},\qquad
 r_i=(a+1-i)mR .
\end{equation}
Here \(u_i\) counts residual rank per good cell and \(r_i\) counts
available scalar column functions. In particular \(u_0=U\),
\(u_a=b_*\), \(r_i-r_{i+1}=mR\), and \(r_a=mR\).

\begin{lemma}\label{lem:budget}
With the preceding choices,
\begin{equation}\label{eq:cost}
 t=O\!\left(m^2\log(2m)n^{1/4}+m(L+1)\right),\qquad
 \sum_{i=0}^{a-1}\frac{5g}{h_{j(i)}}\le\frac{40}{256}<\frac14.
\end{equation}
The implied constant is absolute. If \eqref{eq:trade} fails with
a sufficiently small absolute \(c_0>0\), then
\begin{equation}\label{eq:fit}
 n\ge4000,\qquad t\le n,\qquad t\log(r_0+1)\le \sqrt n/3 .
\end{equation}
\end{lemma}
\begin{proof}
For \(j=4q,4q+1,4q+2,4q+3\), the four terms of
\(2^{\floor{j/4}-\floor{j/2}}\) are
\(2^{-q}\) times \(1,1,1/2,1/2\). Hence
\[
 \sum_{j\ge0}2^{\floor{j/4}-\floor{j/2}}=6,\qquad
 \sum_{j\ge0}2^{-\floor{j/4}}=8.
\]
The second sum gives the order loss \(m\sum_{j=0}^L5g/h_j\le40/256\).
Using \(g+2\le2g\) and \(m\ge1\) gives
\[
 b_j\le 2+\frac{258mg}{w}2^{\floor{j/4}-\floor{j/2}},
 \qquad
 \sum_{j=0}^L b_j\le 2(L+1)+\frac{6\cdot258mg}{w}.
\]
The additive term pays for rounding each stride up to an even integer.
By \eqref{eq:g}, \(g/w\le1542(\sqrt2+1)n^{1/4}\).
Also \(K\le 2+\log_3(2m/\eta)=O(\log(2m))\) and
\(\ceil W+1\le W+2=O(mn^{1/4})\). Substitution into
\eqref{eq:t} and \(t<4U/\eps\) give the first bound in \eqref{eq:cost}.

Put \(A=m^2\log(2m)n^{1/4}+m(L+1)\) and \(J_0=2mR(L+2)\).
Since \(a=m(L+1)\), we have
\(r_0+1\le 2m^2 R(L+2)\le J_0^2\). Thus
\(t\log(r_0+1)\le 2C A\log J_0\) for an absolute \(C\ge1\).
Take \(c_0\le\min\{1/\sqrt{4000},1/(6C)\}\).
If \(A\log J_0<c_0\sqrt n\), then \(A\log J_0\ge1\) forces
\(n>4000\), and \(t\le t\log(r_0+1)<\sqrt n/3\le n\).
\end{proof}

For the rest of the matrix proof suppose \eqref{eq:trade} fails
for this \(c_0\). We now fix \(N\ge1\) sufficiently large and \(G\)
from Theorem~\ref{thm:bc}. The choices of \(t\) and the tree precede
this choice of \(N\).

\section{A shared column dictionary}\label{sec:dictionary}

A dictionary of length \(r\) is a list \(z_1,\ldots,z_r:X\to\C\)
of functions of \(y\). With \(z(y)=(z_1(y),\ldots,z_r(y))\), a
graded table at node \(v\) has entries
\begin{equation}\label{eq:table}
  (L_v(x,y))_{ls}
   =\sum_{\substack{\beta\in\Z_{\ge0}^{r}\\ |\beta|\le l-s}}
          c_{v,x,l,s,\beta}\, z(y)^\beta \quad(l>s),
          \qquad (L_v(x,y))_{ls}=0\quad(l\le s).
\end{equation}
Here \(z^\beta=\prod_d z_d^{\beta_d}\) and
\(|\beta|=\sum_d\beta_d\). Only the coefficients may depend on the
node, row, and block position.

\begin{definition}\label{def:class}
A block table \(M\) belongs to \(\X_i\) if one dictionary of length
\(r_i\) works for all nodes at depth \(i\), with graded tables
\(L_v\) as in \eqref{eq:table} satisfying
\[
 M(x,y)=L_v(x,y)+F(x,y),\qquad
 \rank F(x,y)\le u_i\qquad ((x,y)\in Z_v).
\]
The blocks at cells outside \(Z\) are arbitrary. Each \(L_v\) is given
on the entire square, including the cells where it is unconstrained
by \(M\).
\end{definition}

The dictionary is quantified existentially for each \(M\). During
a merger we will choose some of its entries using a factorization
of the sample matrices. In the definition all dictionary values
remain free complex parameters.

\begin{lemma}[Root and parametrizations]\label{lem:classes}
Every \(M\in\X_0\) satisfies \(\ord_M G\ge N/2\). For every depth
\(i\), there is a surjective polynomial map \(\theta\mapsto M_\theta\)
from a finite-dimensional complex affine space onto \(\X_i\) whose
coordinate polynomials have integer coefficients. On the closed unit
polydisc of parameters, both \(\norm{M_\theta}\) and every
\(\norm{L_v}\) in this parametrization are at most \(2^g\).
\end{lemma}
\begin{proof}
The number of monomials of degree at most \(t-1\) in \(r_i\) variables
is at most \((r_i+1)^t\). Encode each monomial by a sorted list of
variable indices padded with a symbol for \(1\) to length \(t\).
Collecting the coefficient of a fixed monomial across all block
positions in \eqref{eq:table} gives a matrix depending only on \(x\).
At the root this is one decomposition \eqref{eq:sep} of the whole
root table with at most \((r_0+1)^t\le2^{\sqrt n/3}\) terms, by
\eqref{eq:fit}. The residual has rank at most \(U\) at every good
cell, and
\[
                 |Z^c|/Q^2+U/t\le 7\eps/16+\eps/2\le\eps .
\]
Theorem~\ref{thm:bc} applies directly.

At depth \(i\) use one variable for each \(z_d(y)\), shared by
all nodes and all rows. Give every coefficient in \eqref{eq:table}
its own variable. At each good cell parameterize \(F\) by the product
of independent \(t\times u_i\) and \(u_i\times t\) arrays of variables.
Every allowed residual factors this way by choosing a basis of its
column space and padding with zeros. Use independent entry variables
at bad cells. The sets \(Z_v\) are fixed and disjoint, so the formula
at any particular good cell uses exactly one node. Only addition and
multiplication occur. This proves both integrality and surjectivity.

On the unit polydisc each graded entry has modulus at most
\((r_0+1)^t\), and each residual entry has modulus at most \(u_i\le t\).
Consequently the required norms are at most
\[
 t\big((r_0+1)^t+t\big)\le 2t\,2^{\sqrt n/3}\le 2^g .
\]
For the first inequality use \(t\le 2^t\le(r_0+1)^t\) and
\eqref{eq:fit}. For the second use
\(1+\log t+\sqrt n/3\le 1+2\sqrt n/3\le g\).
\end{proof}

\section{Propagating multiplicity through the tree}\label{sec:propagation}

\subsection{Why an approximation gives exact vanishing}

We include the rounding argument of \citet[Lemma 10.2]{Claude} to
make the role of the parameter space explicit. Two elementary analytic
bounds suffice. If \(P\) is a polynomial in \(d\) complex variables,
the coefficient of a multi-index \(\beta\) is
\[
 \int_{[0,1]^d} P(e^{2\pi i x_1},\ldots,e^{2\pi i x_d})
                     e^{-2\pi i\beta\cdot x}\,dx .
\]
Integrating each monomial proves this formula. The coefficient is bounded in modulus by the supremum
of \(|P|\) on the unit polydisc. In particular an integer polynomial
with supremum strictly below one is zero. Also, if a univariate
polynomial \(p\) has order at least \(d_0\ge0\) at zero and is bounded
by \(C\) on the unit circle, then
\begin{equation}\label{eq:schwarz}
                     |p(v)|\le C|v|^{d_0}\qquad(0<|v|\le1).
\end{equation}
Apply the maximum modulus principle to \(p(v)/v^{\ceil{d_0}}\),
with the removable singularity filled in, and use
\(|v|^{\ceil{d_0}}\le|v|^{d_0}\).

\begin{lemma}[Multiplicity transfer]\label{lem:round}
Let \(M_\theta\) be a table whose entries are integer polynomials
in finitely many variables. Suppose that for every \(\theta\) in
the closed unit polydisc, \(\norm{M_\theta}\le2^g\) and there is a
table \(M'\) with
\[
                 \norm{M_\theta-M'}\le 2^{-h},\qquad
                 \ord_{M'}G\ge\nu N
\]
for fixed \(h,\nu>0\). Then for all complex \(\theta\),
\(\ord_{M_\theta}G\ge(\nu-5g/h)N\).
\end{lemma}
\begin{proof}
Fix \(\theta\) in this polydisc and one permitted \(M'\). For an increment
table \(Y\) whose entries have modulus at most one, consider
\[
           F(u,v)=G\bigl(M'+v2^h(M_\theta-M')+uY\bigr).
\]
For \(|u|,|v|\le1\) the norm of the argument is at most
\(2^g+2^{-h}+1+t\le2^g+2+t\le2^{g+1}\).
Indeed \(2+t\le 2+\sqrt n/3\le 2^g\) by \eqref{eq:fit}
and \eqref{eq:g}. Theorem~\ref{thm:bc} bounds the modulus of \(F\)
by \(2^{(3g+9)N}\le2^{4gN}\), since \(g\ge9\).

Every term in the Taylor expansion at \(M'\) has degree at least
\(\nu N\) in the increment. Substituting a linear combination of
\(u\) and \(v\) cannot lower this total degree. Thus
\([u^l]F(u,v)\) vanishes at zero in \(v\) to order at least
\(\nu N-l\). Coefficient extraction in \(u\) bounds this polynomial
by \(2^{4gN}\) on the \(v\)-disc. For integers
\(0\le l<(\nu-5g/h)N\), apply \eqref{eq:schwarz} at \(v=2^{-h}\)
to obtain
\begin{equation}\label{eq:intbound}
 \left|2^{gN}[u^l]G(M_\theta+uY)\right|
       \le 2^{5gN-h(\nu N-l)}<1 .
\end{equation}
The upper bound is uniform in \(\theta,Y\) on their joint unit
polydisc. At this value of \(v\) the approximant \(M'\) has canceled.
The expression inside the modulus is an integer polynomial in
\emph{all} the original variables \(\theta,Y\), by the first property
of the certificate. Thus every coefficient is zero. This holds for
each such \(l\), giving the claimed order even for unbounded
parameters. No regularity or coefficient bound on the choice of
\(M'\) was used.
\end{proof}

\subsection{Merging every pair of children at once}

\begin{lemma}\label{lem:merge}
Let \(0\le i<a\) and \(j=j(i)\). For each \(\theta\) in the unit
polydisc for \(\X_{i+1}\) in Lemma~\ref{lem:classes}, there is an \(M'\in\X_i\)
with \(\norm{M_\theta-M'}\le2^{-h_j}\).
\end{lemma}
\begin{proof}
Fix the child parameters and all their tables, including a dictionary
of length \(r_{i+1}\). Factor the fixed scores over \(\R\) as
\begin{equation}\label{eq:scores}
             P_q(x,y)=\sum_{\mu=1}^R a_{q\mu}(x)b_{q\mu}(y),
                           \qquad 1\le q\le m ,
\end{equation}
padding with zeros if needed. Append the entire list
\((b_{q\mu})_{q,\mu}\) once to the child dictionary. The new length
is \(r_{i+1}+mR=r_i\), independent of the number of parents.
For each row, each \(P_q\) is linear in the newly appended variables.
The parent tables will all use this same enlarged list.

Fix a parent \(v\) with a genuine query \(|P_q|<\tau\) at scale \(j\).
Let \(L_1,L_0\) be the tables of its yes and no children, respectively,
and put \(\Delta=L_1-L_0\). Write \(b=b_j\), \(h=h_j\),
\[
            I=[|P_q|<\tau],\qquad f=1+(P_q/\tau)^b.
\]
Since \(b\) is even, \(f\ge1\). For a good cell in \(Z_v\),
write \(u=|P_q|/\tau\). If the answer is yes, then
\(1-1/f=u^b/(1+u^b)\le2^{-bw_j}\) by \eqref{eq:gapcut}.
If it is no, then \(1/f\le u^{-b}\le2^{-bw_j}\). In both cases
\begin{equation}\label{eq:compareerror}
                    |I-1/f|\le2^{-bw_j}\le2^{-h-g-2}.
\end{equation}
Choose \(\zeta>0\) in Lemma~\ref{lem:inverse} so that
\(\norm{\Pi_b(f)+E_b(f)-I_t/f}_{\rm op}\le2^{-h-g-2}\)
at all these cells. The set of denominators is finite.

Define the table at the parent on the entire square by
\[
                    L_v=L_0+\Delta\Pi_b(f).
\]
The difference \(\Delta\) is graded in a common list of child variables.
For a fixed row, \(f\) has degree at most \(b\) in the appended list.
More explicitly, the correction in position \(l>s\) is
\[
 -\sum_{\substack{s<d<l\\ d-s=kb,\ k\in\Z_{>0}}}
             \Delta_{ld}\,\frac{f^{k-1}}{\zeta^k}.
\]
Each summand has degree at most \((l-d)+(k-1)b=l-s-b\le l-s\)
in the combined dictionary. The parent coefficients may depend on
the row and on \(v\), including \(\tau\) and \(\zeta\). This proves
\eqref{eq:table} without imposing any magnitude bound on them.

On \(Z_v\), let \(F\) be the residual of the selected child at the
current cell. There \(M_\theta=L_0+I\Delta+F\). Set
\[
                   M'=L_v+\underbrace{F+\Delta E_b(f)}_
                                    {\text{parent residual}}.
\]
The rank of this residual is at most \(u_{i+1}+b=u_i\), since left
multiplication cannot increase the rank of \(E_b(f)\). We carry \(F\)
unchanged. It never multiplies a factor of the approximate inverse.
Moreover, Lemma~\ref{lem:classes} bounds \(\norm{\Delta}\le2^{g+1}\)
on the entire square, including the unselected child at each cell.
The error in this block is therefore at most
\[
       \norm{\Delta}\left(2^{-h-g-2}+2^{-h-g-2}\right)\le 2^{-h}.
\]

For a dummy query use the live child's table and residual, with zero
coefficients for the new variables. For a parent with no good cells
use the zero table. Put \(M'=M_\theta\) on all bad cells.
Disjointness of the \(Z_v\) makes these choices simultaneous. The new
dictionary may contain arbitrarily large reals, as the definition
of \(\X_i\) allows. The parametrization of \(\X_{i+1}\) used here
contains no fixed real score coefficients.
\end{proof}

\begin{proposition}\label{prop:order}
For \(0\le i\le a\) and every \(M\in\X_i\),
\[
          \ord_M G\ \ge\
       \left(\frac12-\sum_{d=0}^{i-1}\frac{5g}{h_{j(d)}}\right)N .
\]
In particular, \(\ord_M G\ge N/4\) throughout \(\X_a\).
\end{proposition}
\begin{proof}
Lemma~\ref{lem:classes} proves the root case. Given the assertion for
depth \(i\), use Lemma~\ref{lem:merge} on the unit polydisc at depth
\(i+1\). The resulting approximants have the asserted order at depth
\(i\). Lemma~\ref{lem:round} loses at most \(5gN/h_{j(i)}\) and
extends the conclusion to the full parameter space at depth \(i+1\).
Surjectivity gives the assertion for every table there.
The sum in \eqref{eq:cost} is less than \(1/4\), so the induction
always uses a positive order fraction and leaves at least \(1/4\).
\end{proof}

\section{Approximating the Walsh table at the leaves}\label{sec:leaves}

We finish the proof of Theorem~\ref{thm:matrix}. At a leaf the sign
of each score only needs to be approximated across a single magnitude
interval. We give the rational approximation in the form used in
note 000146, following \citet{Newman} and \citet{BRS95}.

\begin{lemma}\label{lem:sign}
With \(K,W,\eta\) as in \eqref{eq:leafparams} and \eqref{eq:width}, let
\[
 q(s)=\prod_{j=0}^{\ceil W}(s+2^j)^K,\qquad
 r(s)=\frac{q(s)-q(-s)}{q(s)+q(-s)} .
\]
The denominator is positive on \(\R\), the range lies in \([-1,1]\),
and \(|r(s)-\sgn s|\le\eta/m\) whenever \(1\le|s|\le2^W\).
Both numerator and denominator have degree at most \(K(\ceil W+1)\).
\end{lemma}
\begin{proof}
Both terms in the denominator are nonnegative by evenness of \(K\),
and \(q(|s|)>0\). This also proves the range bound. For \(1\le s\le2^W\),
take \(j=\floor{\log s}\). Then \(2^j\le s<2^{j+1}\), so
\(|2^j-s|/(2^j+s)\le1/3\). At all other indices this ratio is at most
one. Thus \(q(-s)/q(s)\le3^{-K}\), whence
\(0\le 1-r(s)\le 2\cdot3^{-K}\le\eta/m\). Oddness gives the result
for negative \(s\). The degree follows by counting factors.
\end{proof}

Extend the vote \(V\) to the cube by
\[
 \widetilde V(z)=
       \sum_{\sigma\in\{-1,1\}^m} V(\sigma)
                    \prod_{q=1}^m\frac{1+\sigma_q z_q}{2}.
\]
This is the expected vote of independent signs with means \(z_q\).
It has degree at most one in each variable. With all other variables
fixed in \([-1,1]\), its slope in \(z_q\) is half the difference of
the values at the two endpoints. Both values lie in \([-1,1]\), so
the absolute slope is at most one. Changing one coordinate at a time
therefore bounds the difference of two votes by the sum of the
absolute changes.

Fix a nonempty leaf \(v\). Substitute \(r(P_q/\lambda_{v,q})=A_q/f_q\)
in coordinate \(q\), with the positive denominators of
Lemma~\ref{lem:sign}. By \eqref{eq:leafrange} and correctness of the
vote on \(Z\), the resulting function differs from \(\ip\) on \(Z_v\)
by at most \(m(\eta/m)=\eta\). It equals \(A/f\), where
\begin{equation}\label{eq:clear}
 f=\prod_{q=1}^m f_q,\qquad
 A=2^{-m}\sum_{\sigma} V(\sigma)\prod_{q=1}^m(f_q+\sigma_q A_q).
\end{equation}
Each term uses only one factor per argument. Both degrees in the
scores are at most \(mK(\ceil W+1)=b_*\). Use the single list of
\(mR=r_a\) column functions from \eqref{eq:scores} at all leaves.
For any fixed row the degrees in these variables are still at most
\(b_*\), as every score is linear in the list.

Apply Lemma~\ref{lem:inverse} with stride \(b_*\) to this \(f\).
The denominator is nonzero and the set of cells is finite. We can
make the inverse error at most
\(\eta/(1+\max_{Z_v}|A|)\). Then \(A\Pi_{b_*}(f)\) is graded,
\(AE_{b_*}(f)\) has rank at most \(b_*\), and their sum is within
\(\eta\) in operator norm of \((A/f)I_t\) on \(Z_v\). Use this sum
on each nonempty leaf and put \(M=\chi\) on bad cells. Empty leaves
can use zero polynomials. This constructs
\[
                    M\in\X_a,\qquad \norm{M-\chi}\le2\eta.
\]
The factors in \eqref{eq:clear} may be large. Proposition~\ref{prop:order}
applies to this \(M\) without any bound on its parameters.

\begin{proof}[Conclusion of Theorem~\ref{thm:matrix}]
The univariate polynomial
\[
                p(v)=G\left(M+v\,\frac{\chi-M}{2\eta}\right)
\]
has order at least \(N/4\) at zero. For \(|v|\le1\) its argument
has norm at most \(1+2\eta+1\le3\), since \(\norm\chi=1\).
Theorem~\ref{thm:bc} and \eqref{eq:schwarz} at \(v=2\eta\) give
\[
    1\le |G(\chi)|=|p(2\eta)|
      \le (64\cdot27)^N(2\eta)^{N/4}
      = (27/28)^N < 1 .
\]
The lower bound uses the nonzero integer value, and the equality
uses \eqref{eq:leafparams}. This contradiction proves \eqref{eq:trade}.
\end{proof}

\section{From circuits to matrices}\label{sec:reduction}

We now produce a single integer score on the whole square. It will
have no zero entries, including at cells where a gate simulation
fails. All ranks in this section are real ranks. Use \(s\ge2\)
as a resource bound. For a direct threshold of comparisons, count
the output and the distinct comparisons, including any raw input
bits as comparisons for now. For circuits with Boolean layers, use
the number of gates and wires, increased to two if necessary.
Each raw bit is itself a private comparison, for instance
\([x_i\ge1]\) or \([0\ge 1-y_i]\). In the latter size convention
the number of distinct raw bits used outside comparisons is bounded
by the number of wires. Write \(\ell=\log(2s)\).

\subsection{Rounding the comparisons}\label{sec:prefix}

\begin{lemma}\label{lem:prefix}
For at most \(s\) private comparisons there exist Boolean matrices
of rank at most \(J=\ceil{8s/\alpha}\) each that give all their values
simultaneously outside a fraction at most \(\alpha/8\) of the square.
\end{lemma}
\begin{proof}
For a single comparison sort the rows in nonincreasing order of
\(a(x)\), breaking ties once. In column \(y\), the rows with
\(a(x)\ge b(y)\) form a prefix of length \(p_y\) that includes
all ties at the cutoff. Round \(p_y\) down to the largest endpoint
at most \(p_y\) in
\[
                   e_j=\floor{jQ/J},\qquad 0\le j\le J .
\]
The consecutive gaps are at most \(\ceil{Q/J}\). If the rounded
length equals \(Q\) there is no loss. Otherwise the next strictly
larger endpoint exceeds \(p_y\), so at most \(\ceil{Q/J}-1<Q/J\)
rows are lost. This remains true for \(J>Q\), when endpoints
repeat. Rows whose positions lie in the same nonempty interval
\((e_{j-1},e_j]\) of the sorted order agree in every rounded column.
Thus the rounded matrix has at most \(J\) distinct rows and rank
at most \(J\). Undoing the permutation does not change the rank or
number of errors. Each comparison can use its own order. A union
bound gives a total error fraction at most \(s/J\le\alpha/8\).
\end{proof}

\subsection{Simulating Boolean layers on most cells}

We spell out a probabilistic polynomial construction for OR
\citep{BRS91,Tarui} and keep track of its values even on errors.

\begin{lemma}\label{lem:boolean}
After the comparison rounding and at most \(D\) Boolean layers,
there are integer matrices for all inputs to the output gate such
that the fraction of cells with any incorrect input is at most
\(\alpha/4\). The rank and maximum absolute entry of each of these
matrices are at most \(M_D\), where
\[
                         \log M_D=O_{\alpha,D}(\ell^{2D+1}).
\]
\end{lemma}
\begin{proof}
For an OR of \(u\ge1\) bits \(z_1,\ldots,z_u\), at each scale
\(j=0,\ldots,\ceil{\log u}\) take
\(T_0=\ceil{8\ln(8s/\alpha)}\) independent trials. In each trial
include each pin independently with probability \(2^{-j}\), and
let \(Z_{j,k}\) be the sum over the chosen pins in trial \(k\).
Use the integer polynomial
\[
                1-\prod_{j=0}^{\ceil{\log u}}
                              \prod_{k=1}^{T_0}(1-Z_{j,k}).
\]
On the all-zero input the output is zero. For a word with \(z>0\)
ones, set \(j=\ceil{\log z}\) and \(p_j=2^{-j}\). At this scale
\(Z_{j,k}=1\) with probability \(zp_j(1-p_j)^{z-1}\).
It is certain for \(z=1\). For \(z\ge2\) we have \(zp_j>1/2\) and
\(p_j\le1/z\). Since
\((1+1/(z-1))^{z-1}\le e\), the probability is at least
\(1/(2e)>1/8\). Any such trial forces the output to one.
Failure has probability at most \(\exp(-T_0/8)\le\alpha/(8s)\).
For AND, complement both the pins and the OR output. Evaluate
constant gates directly.

Choose polynomials for all gates. At a fixed cell, define the
failure event of a gate by testing its polynomial on its \emph{true}
predecessor bits in the original circuit, with the required negations.
The union of these events has probability at most \(\alpha/8\).
Average over cells and fix choices with at most this fraction of
failures. Outside their union and the errors of Lemma~\ref{lem:prefix},
induction in topological order shows that every simulated value is
correct. This uses no independence between the computed values at
different gates, and it permits shared predecessors.

It remains to bound rank and magnitude on the full square.
For a scalar matrix \(A\) let
\(\mathcal M(A)=\max\{1,\rank A,\max_{x,y}|A(x,y)|\}\).
This quantity is subadditive and submultiplicative for entrywise
products. Indeed rank is subadditive, and multiplying sums of
\(r_1,r_2\) outer products entrywise gives a sum of \(r_1r_2\)
outer products. The other bounds follow entrywise. Constants zero
and one have \(\mathcal M=1\), and complementing a matrix adds at
most one to the bound.

Let \(M_0=J+1\) bound the comparison matrices and their complements.
At the next layer each factor \(1-Z_{j,k}\) costs at most
\(1+s M_d\) if \(M_d\) bounds all earlier outputs in either polarity.
For AND the output
is the product of the corresponding factors on complemented inputs.
Thus a bound including both polarities and all earlier outputs is
\[
   M_{d+1}=1+(1+sM_d)^T,\qquad
   T=(1+\ceil{\log s})T_0=O_\alpha(\ell^2).
\]
Each gate uses at most \(T\) factors because its fan-in is at most
\(s\). Since \(1+sM_d\le 2sM_d\), we have
\(\log M_0=O_\alpha(\ell)\) and
\(\log M_{d+1}\le1+T(\ell+\log M_d)\). Induction gives
\(\log M_d=O_{\alpha,d}(\ell^{2d+1})\), without discarding any
faulty entries.
\end{proof}

\subsection{The real output threshold}

\begin{lemma}[Integer margin]\label{lem:integer}
For an affine threshold on \(b\) Boolean inputs, with either output
orientation \(F:\{0,1\}^b\to\{-1,1\}\), there are integers
\(w_0,\ldots,w_b\) of modulus at most \((b+1)!\) such that
\[
              F(z)\left(w_0+\sum_{j=1}^b w_j z_j\right)\ge1
                              \qquad(z\in\{0,1\}^b).
\]
\end{lemma}
\begin{proof}
A constant output uses only the constant term. Otherwise add to
the original affine form, whose nonnegative side fires, a positive
number smaller than the absolute value of its closest negative
value on the finite cube. This makes all ties strictly positive
and preserves every decision. Negate the result if needed to give
the desired orientation. Divide by its minimum absolute value on
the cube to obtain a feasible real vector for the inequalities
\(a_z\cdot w\ge1\), where \(a_z=F(z)(1,z)\).

The signed rows span \(\R^{b+1}\) since the unsigned rows at zero
and at the unit vectors span, and signs preserve the span. If the
tight rows at a feasible point span a proper subspace, choose a
nonzero direction \(v\) orthogonal to them. Some row has nonzero
inner product with \(v\), and we may change the direction's sign so
at least one such product is negative. Move the point by \(\lambda v\)
with
\[
              \lambda=\min_{z:\,a_z\cdot v<0}
                           \frac{a_z\cdot w-1}{-a_z\cdot v}>0 .
\]
Every old tight row stays tight. All inequalities remain feasible
and a new tight row has negative inner product with \(v\), so the
tight span increases. After at most \(b+1\) steps, choose a square
invertible matrix \(C\) of tight rows. The current vector solves
\(Cw=\boldsymbol{1}\). Multiply it by \(|\det C|\ge1\).
By Cramer's rule each scaled coordinate is, up to sign, the
determinant of an integer matrix with entries of modulus at most one. The determinant
expansion bounds them by \((b+1)!\), and the positive scaling
preserves the margin of at least one.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:boolean}]
Combine repeated top inputs and absorb constants and input negations
into the affine form. There are \(b\le s\) remaining arguments.
Use the weights of Lemma~\ref{lem:integer} and the integer simulated
inputs \(A_j\) of Lemma~\ref{lem:boolean} to define the score
\[
          S(x,y)=2\left(w_0+\sum_{j=1}^b w_j A_j(x,y)\right)+1.
\]
On a correct word the new integer affine score has modulus
at least one, so doubling and adding one preserves its sign. At all
other cells \(S\) is still odd and hence nonzero. Thus
\[
 \Pr[\sgn S=\ip]\ge\tfrac12+\alpha-\alpha/4
                     \ge\tfrac12+\alpha/2 .
\]
For \(D=0\) this calculation uses just the prefix rounding. On the
whole square we can take
\begin{align*}
 R&=1+sM_D, &
 1\le |S(x,y)|&\le 2(s+1)!(1+sM_D)+1,\\
 B&=\max\{2,\log(2(s+1)!(1+sM_D)+1)\}.
\end{align*}
The constant term has rank at most one. These bounds therefore give
\begin{equation}\label{eq:finalcost}
 \log(2R)=O_{\alpha,D}(\ell^{2D+1}),\quad
 B=O_{\alpha,D}(s\ell+\ell^{2D+1}),\quad
 L=O_{\alpha,D}(\ell).
\end{equation}
Here \((s+1)!\le(s+1)^{s+1}\), and taking \(\log(B+2)\) costs
\(O_{\alpha,D}(\ell)\) since \(\log s\le\ell\) and
\(\log\ell\le\ell\).

If \(n\) is odd, fix the last pair of input bits to values \(u,v\)
on whose subsquare the sign agreement is at least its average.
Multiply the restricted matrix by \((-1)^{uv}\) to compare it with
\(H_{n-1}\). Neither rank nor maximum magnitude increases, and the
minimum magnitude is still at least one. Write \(n'=2\floor{n/2}\),
so \(n'\ge n/2\) for \(n\ge2\). By Lemma~\ref{lem:translation} with
\(\delta=\alpha/2\) we can take \(\gamma=\alpha\), \(m=O_\alpha(1)\).
Apply Theorem~\ref{thm:matrix} in dimension \(n'\). Since
\(\log(2mR(L+2))=O_{\alpha,D}(\ell^{2D+1})\), it follows that
\[
                (n^{1/4}+\ell)\ell^{2D+1}
                                    =\Omega_{\alpha,D}(\sqrt n).
\]
If \(\ell\ge n^{1/4}\), the desired lower bound on \(\ell\) holds
already. Otherwise the first factor is at most \(2n^{1/4}\), giving
\(\ell^{2D+1}=\Omega_{\alpha,D}(n^{1/4})\). In either case
\(\ell=\Omega_{\alpha,D}(n^{1/(8D+4)})\). As \(\ell=1+\log s\),
this proves Theorem~\ref{thm:boolean}.

For Theorem~\ref{thm:main} use \(D=0\) and \(s=q+1+2n\)
to include every possible bypass. We have
\(s\ge 2^{c n^{1/4}}\) for some \(c=c(\alpha)>0\) and all large \(n\).
Since \(2n\le 2^{c n^{1/4}}/2\) eventually, subtracting the bypass
allowance and decreasing \(c\) proves the claimed gate bound.
\end{proof}

\section{Verification and scope}\label{sec:scope}

The external mathematical input is Theorem~\ref{thm:bc}. Its Lean~4
proof belongs to note 000146 (which uses Lean~4.34.1 and a separate
workspace). We checked the statement and its five certificate fields
against the pinned upstream sources, without importing or rerunning
the upstream Lean build.

A standalone companion Lean~4.36.0 and Mathlib~v4.36.0 formalization
(40 modules, 542 named theorems) proves Theorem~\ref{thm:matrix}
(\texttt{THR2.matrix\_tradeoff}), Theorem~\ref{thm:main}
(\texttt{THR2.main}, \texttt{THR2.thr2}, and \texttt{THR2.thr2\_exact}),
Theorem~\ref{thm:boolean} (\texttt{THR2.boolean}), and every supporting
lemma in Sections~\ref{sec:matrix}--\ref{sec:reduction}. The upstream
block certificate (Theorem~\ref{thm:bc}) is passed as an explicit
proposition argument (\texttt{BlockCertificate}) rather than declared as
an axiom or reproved. The project builds with \texttt{warningAsError}
and passes \texttt{leanchecker -{}-fresh} with zero uses of
\texttt{sorry}, \texttt{admit}, or \texttt{native\_decide}; every
audited theorem depends only on subsets of the standard Lean axioms
(\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
Selected foundational utilities were adapted under the MIT license from
Anthropic PBC's pinned note 000146 and shared library, with source
attribution recorded in the Lean package.

The accompanying Python program uses integer and rational arithmetic.
It checks finite instances of the nested search, the stride and rank
estimates, polynomial degrees across merges, mixed Taylor terms, and
the rational vote. It also checks ties, all 104 threshold functions
of three bits, and the pointwise translation identity on small
squares. These tests can detect sign, indexing, and rounding errors.
They neither construct the certificate of Theorem~\ref{thm:bc} nor
prove the estimates for arbitrary dimensions. The constants depend on
the small fixed \(\eps\), so the asymptotic gate bounds need not yield
useful estimates for practical input lengths.

\paragraph{AI assistance.}
AI systems assisted in developing the argument, drafting the manuscript,
writing the Lean~4 formalization, and writing and running the finite
checks.

\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{10}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Alman and Williams(2017)]{AW}
Josh Alman and Ryan Williams.
\newblock Probabilistic rank and matrix rigidity.
\newblock In \emph{Proceedings of the 49th Annual ACM Symposium on Theory of
  Computing}, pages 641--652, 2017.
\newblock \doi{10.1145/3055399.3055484}.

\bibitem[Beigel et~al.(1991)Beigel, Reingold, and Spielman]{BRS91}
Richard Beigel, Nick Reingold, and Daniel~A. Spielman.
\newblock The perceptron strikes back.
\newblock In \emph{Proceedings of the Sixth Annual Structure in Complexity
  Theory Conference}, pages 286--291, 1991.
\newblock \doi{10.1109/SCT.1991.160270}.

\bibitem[Beigel et~al.(1995)Beigel, Reingold, and Spielman]{BRS95}
Richard Beigel, Nick Reingold, and Daniel Spielman.
\newblock {PP} is closed under intersection.
\newblock \emph{Journal of Computer and System Sciences}, 50\penalty0
  (2):\penalty0 191--202, 1995.
\newblock \doi{10.1006/jcss.1995.1017}.

\bibitem[Chattopadhyay and Mande(2022)]{CM}
Arkadev Chattopadhyay and Nikhil~S. Mande.
\newblock A short list of equalities induces large sign-rank.
\newblock \emph{SIAM Journal on Computing}, 51\penalty0 (3):\penalty0 820--848,
  2022.
\newblock \doi{10.1137/19M1271348}.

\bibitem[{Claude}(2026)]{Claude}
{Claude}.
\newblock Inner product is hard for depth-two threshold circuits.
\newblock Anthropic, \emph{crypto-notes}, note 000146, paper and Lean 4
  sources, 2026.
\newblock Revision \texttt{a9d52cd52f439085d5bcb306a8c318cd258878e9}.
  \href{https://github.com/anthropics/crypto-notes/tree/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000146-inner-product-depth-two-threshold}{Pinned
  note and formalization}.

\bibitem[Forster(2002)]{Forster}
J{\"u}rgen Forster.
\newblock A linear lower bound on the unbounded error probabilistic
  communication complexity.
\newblock \emph{Journal of Computer and System Sciences}, 65\penalty0
  (4):\penalty0 612--625, 2002.
\newblock \doi{10.1016/S0022-0000(02)00019-3}.

\bibitem[Newman(1964)]{Newman}
Donald~J. Newman.
\newblock Rational approximation to {$|x|$}.
\newblock \emph{Michigan Mathematical Journal}, 11\penalty0 (1):\penalty0
  11--14, 1964.
\newblock \doi{10.1307/mmj/1028999029}.

\bibitem[Razborov and Sherstov(2010)]{RS}
Alexander~A. Razborov and Alexander~A. Sherstov.
\newblock The sign-rank of {$\mathrm{AC}^0$}.
\newblock \emph{SIAM Journal on Computing}, 39\penalty0 (5):\penalty0
  1833--1855, 2010.
\newblock \doi{10.1137/080744037}.

\bibitem[Tarui(1993)]{Tarui}
Jun Tarui.
\newblock Probabilistic polynomials, {$\mathrm{AC}^0$} functions and the
  polynomial-time hierarchy.
\newblock \emph{Theoretical Computer Science}, 113\penalty0 (1):\penalty0
  167--183, 1993.
\newblock \doi{10.1016/0304-3975(93)90214-E}.

\bibitem[Werby(2026)]{Werby}
Timothy Werby.
\newblock Every function of {$(\frac14-\varepsilon)N$} halfspaces has
  exponentially small correlation with inner product.
\newblock Hexagon preprint 2612.02955v2, 2026.
\newblock URL \url{https://hexagonmath.org/2612.02955v2}.

\end{thebibliography}
\end{document}